\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[a4paper,margin=27mm]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,longtable,array,microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\Zp}{\mathbf Z_p}
\newcommand{\Zloc}{\mathbf Z_{(p)}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Newton-Mahler hierarchies for the fixed-parameter form of Sun's Conjecture 10},
  pdfauthor={Guanglei},
  hidelinks}

\title{Newton--Mahler hierarchies for the fixed-parameter form of Sun's Conjecture 10}
\author{Guanglei\\[2pt]
 \small Independent researcher\\
 \small \href{mailto:glle24@m.fudan.edu.cn}{\nolinkurl{glle24@m.fudan.edu.cn}}}
\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Fix $x=a/b\in(0,1)$ with $\gcd(a,b)=1$ and a prime $p>3$ with
$p\equiv\pm1\pmod b$, and let $w_{p,n}(x)$ be the normalized difference of
truncated ${}_2F_1$ sums in Sun's Conjecture~10.  Guo and Ni proved that
$w_{p,n}(x)$ is a $p$-adic integer for every $n\ge1$, which is the first
part of the conjecture.  We prove that the finite differences of
$w_{p,n}(x)$ in the truncation parameter satisfy
$v_p(\Delta^j w_{p,n}(x))\ge\min(j,p-3)$ for all $n,j\ge1$.  Consequently,
for every $h\le p-3$, the value of $w_{p,n}(x)$ modulo $p^h$ is given by
the first $h$ terms of its Newton expansion in $n$.  The case $h=2$ is the
affine congruence $w_{p,n}(x)\equiv w_{p,1}(x)+(n-1)p\,c_{p,x}\pmod{p^2}$,
which is the second part of the conjecture for fixed $x$.  We also
determine the slope: $c_{p,x}$ is congruent modulo $p$ to
$\pm(-B_{p-3}/3+T)$, where $T$ is an explicit alternating sum of harmonic
numbers, and the sign and $T$ depend only on the residue of $-x$ modulo
$p$.  Exact values at $p=5$, $c_{5,1/2}\equiv0$ and
$c_{5,1/6}\equiv3\pmod5$, show that the slope depends on $x$: a single
slope for all parameters, as a literal reading of the conjecture would
require, does not exist.  The proof uses a length-$p$ block quotient,
weighted Mahler estimates, an associated-graded calculation over
$\mathbf F_p$ and an exact signed Newton--Abel identity.  The complete
second associated-graded calculation is included in an appendix; no
computational verification is used as a substitute for that proof.
\end{abstract}

\noindent\textbf{Proof map.}
\begin{center}
\begin{minipage}{0.88\textwidth}
\centering\small
Guo--Ni integrality
$\Longrightarrow$ length-$p$ block quotient $U_R$
$\Longrightarrow$ ordinary Mahler band
\\[2pt]
$\Longrightarrow$ associated-graded extra band and endpoint
$\Longrightarrow$ exact signed Newton--Abel identity
\\[2pt]
$\Longrightarrow$ long anchors and valuation bootstrap
$\Longrightarrow$ Newton hierarchy and affine congruence.

\medskip
The explicit slope follows through a separate branch:
\\[2pt]
$c$--Mahler bridge
$\Longrightarrow$ complete second associated layer
$\Longrightarrow$ node recurrence and boundary value.
\end{minipage}
\end{center}

\tableofcontents
\clearpage

\section{Statement, quantifiers, rings, and main theorem}\label{sec:statement}

Fix first
\[
 x=\frac ab\in(0,1),\qquad (a,b)=1,
\]
then choose a prime
\[
 p>3,\qquad p\equiv\pm1\pmod b,
\]
and only after these choices let $n$ vary.  Put
\[
 A_k=A_k(x)=\frac{(x)_k(1-x)_k}{(k!)^2},\qquad
 S_N=S_N(x)=\sum_{k=0}^{N-1}A_k,
\]
\[
 \boxed{D_n:=n^2A_n},\qquad
 \varepsilon=\varepsilon_{p,x}=(-1)^{\langle-x\rangle_p},
\]
and form the exact quotient in $\mathbf Q_p$
\begin{equation}
 w_{p,n}=w_{p,n}(x)=
 \frac{S_{pn}-\varepsilon S_n}{p^2D_n}.
\label{eq:main:1-1:1}
\end{equation}
The denominator in \eqref{eq:main:1-1:1} is not assumed to be a unit.  The quotient is
formed exactly in the field $\mathbf Q_p$; its integrality is the
published Guo--Ni input stated in Section~\ref{sec:guoni}.

\paragraph{Congruence convention.}
An exact identity involving a nonunit denominator is an identity in
$\mathbf Q_p$.  A congruence $X\equiv Y\pmod{p^r}$ means
$v_p(X-Y)\ge r$ in $\mathbf Q_p$.  When $X,Y\in\mathbf Z_p$, this is the
usual congruence in $\mathbf Z_p/p^r\mathbf Z_p$.  Cancellation inside a
congruence is used only for a proved $p$-adic unit.  Singular Pochhammer
factors are extracted or cross-multiplied before any inverse expansion.

\begin{theorem}[Newton hierarchy and fixed-parameter Sun congruence]\label{thm:main}
For every admissible fixed pair $(p,x)$, all $n\ge1$, and all $j\ge1$,
\begin{equation}
 \boxed{
 v_p\!\left(\Delta^j w_{p,n}(x)\right)
 \ge \min(j,p-3).}
\label{eq:main:1-2:1}
\end{equation}
Consequently, for every $1\le h\le p-3$,
\begin{equation}
 \boxed{
 w_{p,n}(x)\equiv
 \sum_{j=0}^{h-1}\binom{n-1}{j}\Delta^jw_{p,1}(x)
 \pmod{p^h}.}
\label{eq:main:1-3:1}
\end{equation}
In particular,
\begin{equation}
 c_{p,x}:=\frac{w_{p,2}(x)-w_{p,1}(x)}p\in\mathbf Z_p
\label{eq:main:1-4:1}
\end{equation}
and
\begin{equation}
 \boxed{
 w_{p,n}(x)\equiv
 w_{p,1}(x)+(n-1)p\,c_{p,x}
 \pmod{p^2}.}
\label{eq:main:1-5:1}
\end{equation}
Let
\[
 \rho=\langle-x\rangle_p,\qquad
 d=\min(\rho,p-1-\rho),\qquad \varepsilon=(-1)^d.
\]
With $H_k=\sum_{r=1}^{k}1/r$ and the Bernoulli convention
$B_1=-1/2$, the slope required by \eqref{eq:main:1-5:1} is
\begin{equation}
 \boxed{
 c_{p,x}\equiv
 \varepsilon\left[
 -\frac13B_{p-3}
 +\sum_{k=1}^{d}\frac{(-1)^{k+1}}{k^2}
 \left(4H_k-\frac2k\right)
 \right]\pmod p.}
\label{eq:main:1-6:1}
\end{equation}
Moreover,
\begin{equation}
 \boxed{
 w_{p,1}(x)\equiv
 2\varepsilon\sum_{k=1}^{d}\frac{(-1)^{k+1}}{k^2}
 \pmod p.}
\label{eq:main:1-7:1}
\end{equation}
\end{theorem}

\begin{remark}[Relation to earlier work]\label{rem:new}
Sun's Conjecture~10 \cite[Conjecture~10, p.~10]{Sun19} states, in the
present notation, that
$w_{p,n}(x)\in\mathbf Z_p$ for every $n\ge1$, and that
$w_{p,n}(x)\equiv w_{p,1}(x)+(n-1)p\,c_p\pmod{p^2}$ for some
$c_p\in\mathbf Z_p$ ``depending only on $p$''.  The integrality is the
published theorem of Guo and Ni \cite[Corollary~1.3]{GN23}, proved by means
of a $q$-analogue (Section~\ref{sec:guoni}).  For $n=p^{r-1}$, congruences
modulo $p^{2r}$ between the unnormalized sums had been proved earlier by
Guo and Zudilin \cite[Theorem~3.12]{GZ21} for $x=1/2$, and by Ni
\cite[Theorem~1.1]{Ni21} for $x=s/m$ with $0<s<m$, $p\equiv\pm1\pmod m$ and
$r\ge2$.  When $x(1-x)$ is a $p$-adic unit, the case $n=1$ of the
integrality is equivalent to Z.-H.~Sun's congruence
$S_p(x)\equiv\varepsilon\pmod{p^2}$ \cite{ZHSun14}, which contains the
supercongruences found by Rodriguez-Villegas \cite{RV03} and proved by
Mortenson \cite{Mor03a,Mor03b}.  For $d\ge1$ the base value
\eqref{eq:main:1-7:1} is equivalent to Z.-H.~Sun's evaluation of $S_p(x)$
modulo $p^3$ \cite{ZHSunEuler}.  Comparisons of the truncations at lengths
$pn$ and $n$ are congruences of Dwork type; see Liu \cite{Liu17}, Guo and
Zudilin \cite{GZ21} and Ni \cite{Ni21}, whose $q$-analogues rest on the
creative microscoping of \cite{GZ19}, and, for general frameworks, Dwork
\cite{Dwork69} and Beukers and Vlasenko \cite{BV21a,BV21b}.  To our
knowledge, the hierarchy \eqref{eq:main:1-2:1}, its Newton consequences
\eqref{eq:main:1-3:1}--\eqref{eq:main:1-5:1} and the slope formula
\eqref{eq:main:1-6:1} have not appeared in the literature.
\end{remark}

\begin{remark}[Quantifiers]\label{rem:quantifier}
The slope is indexed by the already fixed parameter $x$.  A single
slope common to all admissible $x$ at a fixed prime is false: exact
arithmetic gives
\[
 c_{5,1/2}\equiv0\pmod5,
 \qquad
 c_{5,1/6}\equiv3\pmod5.
\]
Thus Sun's notation $c_p$ can only be used under the convention that
$(a,b)$ has already been fixed; we use the unambiguous notation
$c_{p,x}$ throughout.
\end{remark}

\paragraph{Precision ledger.}
The proof uses the following kinds of division.
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}}
\hline
Expression & Type of division & Precision control\\
\hline
$w_{p,n}=(S_{pn}-\varepsilon S_n)/(p^2D_n)$
& exact division in $\mathbf Q_p$
& integrality is Guo--Ni; no factor of $D_n$ is cancelled modulo $p^r$ without its valuation\\
$U_R=B_R/A_R$
& exact rational division
& $A_R\ne0$; all modular arguments are made after exact block factorization\\
$\Delta^2U_0/p^3$
& division after an established valuation
& the extra Mahler band proves $\Delta^2U_0\in p^3\mathbf Z_p$\\
Newton--Abel by $p^2N^2A_N$
& exact identity in $\mathbf Q_p$
& every congruence records $2+2v_p(N)+v_p(A_N)$ explicitly\\
$c$--Mahler formula
& cross-multiplied identity
& $4p^3A_2c_{p,x}=\varepsilon-U_0+A_1\Delta U_0$ avoids a modular inverse of $A_2$\\
\hline
\end{tabular}
\end{center}

\section{Published input: Guo--Ni integrality}\label{sec:guoni}

We use exactly one external theorem with an infinite quantifier.

\begin{theorem}[Guo--Ni {\cite[Corollary~1.3]{GN23}}]\label{thm:GN}
Let $s,d,m$ be positive integers with $s<d$, and let $p$ be an odd
prime satisfying $p\equiv\pm1\pmod d$.  Then
\begin{equation}
\frac{
\displaystyle
\sum_{k=0}^{pm-1}
 \binom{-s/d}{k}\binom{(s-d)/d}{k}
-
(-1)^{\langle-s/d\rangle_p}
\sum_{k=0}^{m-1}
 \binom{-s/d}{k}\binom{(s-d)/d}{k}
}{
\displaystyle
p^2m^2
 \binom{-s/d}{m}\binom{(s-d)/d}{m}
}\in\mathbf Z_p.
\label{eq:main:2-1:1}
\end{equation}
\end{theorem}

This is Corollary~1.3 of Guo and Ni \cite{GN23}, which they obtain from
their Theorem~1.2 by taking $n=p$ and letting $q\to1$; they note that it
confirms the first part of Sun's Conjecture~10.

We now verify the exact parameter map.  For every $k\ge0$,
\[
 \binom{-x}{k}=(-1)^k\frac{(x)_k}{k!},
 \qquad
 \binom{x-1}{k}=(-1)^k\frac{(1-x)_k}{k!},
\]
so
\begin{equation}
 \boxed{
 \binom{-x}{k}\binom{x-1}{k}
 =\frac{(x)_k(1-x)_k}{(k!)^2}=A_k(x).}
\label{eq:main:2-2:1}
\end{equation}
Taking
\[
 (s,d,m)=(a,b,n),\qquad x=s/d,
\]
turns the two sums in \eqref{eq:main:2-1:1} into $S_{pn}(x)$ and $S_n(x)$, the
binomial product in the denominator into $A_n(x)$, and the sign into
$\varepsilon_{p,x}$.  Hence \eqref{eq:main:2-1:1} is exactly
\begin{equation}
 \boxed{w_{p,n}(x)\in\mathbf Z_p\qquad(n\ge1).}
\label{eq:main:2-3:1}
\end{equation}
No other part of the Guo--Ni proof is used below.  In particular, the
affine law and the explicit formula for $c_{p,x}$ are not consequences
of integrality alone.

\section{Proof of the Newton hierarchy and the affine
congruence}\label{proof-of-the-newton-hierarchy-and-the-affine-congruence}

\subsection{Weighted Mahler algebra}\label{weighted-mahler-algebra}

Define the Mahler basis \cite{Mah58,Rob00} \[
e_j(R)=\binom Rj
\qquad(j\ge0).
\] For an integer \(\lambda\), put \begin{equation}
\mathcal M_p^{(\lambda)}=
\left\{
 f(R)=\sum_{j\ge0}f_je_j(R):
 v_p(f_j)\ge j+\lambda
\right\}.
\label{eq:main:3-1:1}
\end{equation} The displayed coefficient condition implies uniform convergence on \(\mathbf Z_p\); for sequences initially defined only on \(\mathbf N_0\), the extension is justified in Lemma~\ref{lem:newton-extension}.
Function classes defined by weighted bounds on finite differences, and their
closure under products, appear already in Z.-H.~Sun's work on $p$-regular
functions \cite[\S2]{ZHSun00}; what is specific here is that the
hypergeometric block quotient of Section~\ref{exact-block-factorization-and-the-ordinary-mahler-band} lies in $\mathcal M_p^{(0)}$.

\subsubsection{Exact product law}\label{exact-product-law}

The basis product is \begin{equation}
e_a(R)e_b(R)=
\sum_{k=\max(a,b)}^{a+b}
\frac{k!}{(k-a)!(k-b)!(a+b-k)!}\,e_k(R).
\label{eq:product-law}
\end{equation} The structure constants are integers. Any contribution to output
degree \(k\) has \(a+b\ge k\); hence \begin{equation}
\mathcal M_p^{(\lambda)}\mathcal M_p^{(\mu)}
\subseteq\mathcal M_p^{(\lambda+\mu)}.
\label{eq:main:3-3:1}
\end{equation} Pascal's identity gives \begin{equation}
\Delta e_j=e_{j-1},
\label{eq:main:3-4:1}
\end{equation} so if \(f=\sum f_je_j\), then \(f_j=\Delta^jf(0)\).

\subsubsection{Newton coefficients and the extension from \texorpdfstring{$\mathbf N_0$}{N0} to \texorpdfstring{$\mathbf Z_p$}{Zp}}\label{newton-extension-bridge}

The sequences used below are initially defined only on
\(\mathbf N_0=\{0,1,2,\dots\}\).  The following lemma supplies the
formal bridge to functions on \(\mathbf Z_p\).

\begin{lemma}[Finite Newton interpolation and continuous extension]\label{lem:newton-extension}
Let \(F:\mathbf N_0\to\mathbf Z_p\), and define its Newton coefficients by
\[
 f_j:=\Delta^jF(0)\qquad(j\ge0).
\]
For every \(R\in\mathbf N_0\),
\[
 F(R)=\sum_{j=0}^{R}f_j\binom Rj.
\]
If \(v_p(f_j)\ge j+\lambda\) for all \(j\), then
\[
 \widetilde F(R):=\sum_{j\ge0}f_j\binom Rj
\]
converges uniformly for \(R\in\mathbf Z_p\), belongs to
\(\mathcal M_p^{(\lambda)}\), agrees with the original sequence at every
nonnegative integer, and is its unique continuous extension to
\(\mathbf Z_p\).
\end{lemma}

\begin{proof}
The finite Newton formula follows by induction on \(R\), or equivalently
from the inverse relation between values and forward differences.  For
\(R\in\mathbf Z_p\), every \(\binom Rj\) lies in \(\mathbf Z_p\).  The
hypothesis gives
\[
 \sup_{R\in\mathbf Z_p}\left|f_j\binom Rj\right|_p\le p^{-j-\lambda},
\]
so the series converges uniformly.  At an integer \(R\ge0\), all terms
with \(j>R\) vanish, and the series reduces to the finite Newton formula.
Finally, \(\mathbf N_0\) is dense in \(\mathbf Z_p\); hence two continuous
extensions agreeing on \(\mathbf N_0\) must coincide.
\end{proof}

Henceforth, after the required Newton-coefficient estimate has been
proved for a sequence, the same symbol denotes its unique continuous
extension to \(\mathbf Z_p\).

\subsubsection{Scaling lemma}\label{scaling-lemma}

If \[
G(X)=\sum_{m\ge0}g_mX^m\in\mathbf Z_p[[X]],
\] then \(G(pR)\in\mathcal M_p^{(0)}\). Indeed, \[
\Delta^j R^m\big|_{R=0}=j!S(m,j),
\] where \(S(m,j)\in\mathbf Z\) is a Stirling number, so \begin{equation}
\Delta^jG(pR)\big|_{R=0}
=\sum_{m\ge j}g_mp^m j!S(m,j)
\in p^j\mathbf Z_p.
\label{eq:main:3-5:1}
\end{equation} This lemma is used only after every nonunit denominator factor has
been removed.

\subsubsection{Division-free recurrence lemma}\label{division-free-recurrence-lemma}

\begin{lemma}[Division-free recurrence on a sequence]\label{lem:division-free-recurrence}
Let \(h\in\mathcal M_p^{(0)}\), let
\(F:\mathbf N_0\to\mathbf Z_p\), and suppose
\begin{equation}
 \Delta F(R)=pF(R)h(R)\qquad(R\in\mathbf N_0).
\label{eq:main:3-6:1}
\end{equation}
Then the Newton coefficients \(f_j=\Delta^jF(0)\) satisfy
\(v_p(f_j)\ge j\).  Consequently the series
\(\sum_{j\ge0}f_j\binom Rj\) is the unique continuous extension of the
original sequence and belongs to \(\mathcal M_p^{(0)}\).
\end{lemma}

\begin{proof}
Write \(h_j=\Delta^jh(0)\), so \(v_p(h_j)\ge j\).  Assume inductively
that \(v_p(f_a)\ge a\) for \(0\le a\le n\).  Put
\[
 F_{\le n}(R)=\sum_{a=0}^{n}f_a e_a(R),\qquad
 h_{\le n}(R)=\sum_{b=0}^{n}h_b e_b(R).
\]
By the finite Newton formula, these polynomials agree with \(F\) and
\(h\), respectively, at every integer \(0\le R\le n\).  Since an
\(n\)-th forward difference depends only on the values at
\(0,\dots,n\), the recurrence gives
\[
 f_{n+1}=\Delta^n(pFh)(0)
       =[e_n]\bigl(pF_{\le n}h_{\le n}\bigr).
\]
The product formula \eqref{eq:product-law} is coefficientwise finite:
an output term of degree \(n\) can involve only \(a,b\le n\), and every
nonzero contribution satisfies \(a+b\ge n\).  Its valuation is therefore
at least
\[
 1+v_p(f_a)+v_p(h_b)\ge1+a+b\ge n+1.
\]
Thus \(v_p(f_{n+1})\ge n+1\), completing the induction.  Lemma
\ref{lem:newton-extension} supplies uniform convergence, agreement on
\(\mathbf N_0\), and uniqueness of the extension.  No division by
\(n+1\), a factorial, or any possibly nonunit quantity occurs.
\end{proof}

\subsection{Exact block factorization and the ordinary Mahler
band}\label{exact-block-factorization-and-the-ordinary-mahler-band}

Initially, for \(R\in\mathbf N_0\), set
\begin{equation}
B_R=\sum_{s=0}^{p-1}A_{pR+s},
\qquad
U_R=\frac{B_R}{A_R}.
\label{eq:main:4-1:1}
\end{equation}
The quotient is exact in \(\mathbf Q_p\).  The argument below proves
that its Newton coefficients satisfy the required integral bounds; by
Lemma~\ref{lem:newton-extension}, the same notation \(U(R)\) then
denotes the unique continuous extension to \(\mathbf Z_p\).  We prove
\begin{equation}
\boxed{U\in\mathcal M_p^{(0)}.}
\label{eq:main:4-2:1}
\end{equation}
Consequently,
\begin{equation}
\boxed{v_p(\Delta^jU_R)\ge j\quad(R\in\mathbf Z_p,\ j\ge0).}
\label{eq:main:4-3:1}
\end{equation}
All later assertions quantified over \(R\in\mathbf Z_p\) refer to this
Newton--Mahler extension, not to a new literal Pochhammer definition at
nonintegral \(R\).

\subsubsection{Canonical orientation}\label{canonical-orientation}

Use the symmetry and set \[
y=\min(x,1-x)\le\frac12.
\] Keep the two congruence orientations separate until the following
canonicalization is proved: \begin{equation}
(z,\alpha,d)=
\begin{cases}
(y,y,(p-1)y),&p\equiv1\pmod b,\\
(1-y,y,(p+1)y-1),&p\equiv-1\pmod b.
\end{cases}
\label{eq:main:4-4:1}
\end{equation} Then \begin{equation}
z=-d+p\alpha,
\qquad
0\le d\le\frac{p-1}{2},
\qquad
\{z,1-z\}=\{x,1-x\},
\label{eq:main:4-5:1}
\end{equation} and \begin{equation}
\varepsilon=(-1)^d.
\label{eq:main:4-6:1}
\end{equation} The first equality in \eqref{eq:main:4-5:1} is immediate in both rows. Since
\(-z\equiv d\pmod p\) and \(0\le d<p\), its least residue is \(d\),
proving \eqref{eq:main:4-6:1}.

The two singular numerator indices are \begin{equation}
j_1=d+1,
\qquad
j_2=p-d.
\label{eq:main:4-7:1}
\end{equation} The boundary case \(d=0\) gives \((j_1,j_2)=(1,p)\). The collision
case \(2d=p-1\), equivalent to \(x=1/2\), gives \(j_1=j_2\). In a
collision the two singular factors are still distinct factors and must
both be extracted.

\subsubsection{Macro/local
factorization}\label{macrolocal-factorization}

Put \begin{equation}
M(R)=\frac{A_{pR}(z)}{A_R(z)}
\label{eq:main:4-8:1}
\end{equation} and, for \(1\le j\le p-1\), \begin{equation}
\ell_j(R)=
\frac{(pR+j-1+z)(pR+j-z)}{(pR+j)^2}.
\label{eq:main:4-9:1}
\end{equation} Then \begin{equation}
F_s(R):=\frac{A_{pR+s}(z)}{A_R(z)}
=M(R)\prod_{j=1}^{s}\ell_j(R),
\qquad
U_R=\sum_{s=0}^{p-1}F_s(R).
\label{eq:main:4-10:1}
\end{equation} The local denominator \(pR+j\) has unit constant \(j\) for every
displayed \(j\). A singular local numerator may have zero constant, but
no numerator is inverted.

\subsubsection{Exact macro cancellation before
inversion}\label{exact-macro-cancellation-before-inversion}

The exact ratio is \begin{equation}
\frac{M(R+1)}{M(R)}
=\frac{(R+1)^2}{(R+z)(R+1-z)}
\prod_{j=1}^{p}
\frac{(pR+j-1+z)(pR+j-z)}{(pR+j)^2}.
\label{eq:main:4-11:1}
\end{equation} At the singular indices, \begin{equation}
pR+j_1-1+z=p(R+\alpha),
\label{eq:main:4-12:1}
\end{equation} \begin{equation}
pR+j_2-z=p(R+1-\alpha).
\label{eq:main:4-13:1}
\end{equation} The denominator term at \(j=p\) is \(p^2(R+1)^2\). Extract these
factors exactly. The \(p^2(R+1)^2\) cancels the external numerator, and
\[
(R+\alpha)(R+1-\alpha)=(R+z)(R+1-z)
\] because the unordered pairs \(\{\alpha,1-\alpha\}\) and \(\{z,1-z\}\)
agree. Thus every nonunit factor has disappeared before series
inversion.

With \(X=pR\), the remaining quotient is \begin{equation}
Q(X)=
\frac{
\displaystyle
\prod_{\substack{1\le j\le p\\j\ne j_1}}
(X+j-1-d+p\alpha)
\prod_{\substack{1\le j\le p\\j\ne j_2}}
(X+j+d-p\alpha)
}{
\displaystyle
\prod_{j=1}^{p-1}(X+j)^2
}.
\label{eq:main:4-14:1}
\end{equation} The two exclusions are applied separately even when \(j_1=j_2\).
Every denominator constant is now in \(\mathbf F_p^\times\).

Modulo \(p\), each numerator list runs once through the nonzero residue
classes, as does each denominator list. Therefore \begin{equation}
Q(X)\equiv1\pmod p
\quad\text{coefficientwise in }\mathbf Z_p[[X]].
\label{eq:main:4-15:1}
\end{equation} Write \[
Q(X)=1+pG(X),\qquad G(X)\in\mathbf Z_p[[X]],
\] and set \begin{equation}
H(R)=Q(pR),\qquad h(R)=G(pR)=\frac{H(R)-1}{p}.
\label{eq:main:4-16:1}
\end{equation} The scaling lemma gives \(h\in\mathcal M_p^{(0)}\), and \eqref{eq:main:4-11:1}
becomes \begin{equation}
\Delta M=pMh,
\qquad M(0)=1.
\label{eq:main:4-17:1}
\end{equation}
Before invoking the sequence recurrence lemma, note that
\(H(R)=Q(pR)\in1+p\mathbf Z_p\) for every \(R\in\mathbf N_0\).  Hence the
exact recurrence \(M(R+1)=M(R)H(R)\) and \(M(0)=1\) give
\(M(R)\in\mathbf Z_p^\times\) by induction.  Moreover, each local denominator
\(pR+j\) is a \(p\)-adic unit, so every \(\ell_j(R)\) lies in \(\mathbf Z_p\);
therefore \(F_s(R)\) and \(U_R\) also take values in \(\mathbf Z_p\).  Thus all
value-ring hypotheses of Lemma~\ref{lem:division-free-recurrence} are
satisfied.  The lemma now gives \(M\in\mathcal M_p^{(0)}\).

Each local factor in canonical form is \begin{equation}
\ell_j(R)=
\frac{(pR+j-1-d+p\alpha)(pR+j+d-p\alpha)}{(pR+j)^2}
=G_j(pR),
\label{eq:main:4-18:1}
\end{equation} where \(G_j\in\mathbf Z_p[[X]]\), because \(j\) is a unit. Hence
\(\ell_j\in\mathcal M_p^{(0)}\). Product closure and \eqref{eq:main:4-10:1} prove \eqref{eq:main:4-2:1},
including both orientations, \(d=0\), and the collision.

\subsection{Associated graded, Wilson polynomial, extra band, and
first
break}\label{associated-graded-wilson-polynomial-extra-band-and-first-break}

For \(0\le m\le p-1\) and \(f\in\mathcal M_p^{(0)}\), define \begin{equation}
\operatorname{Sym}_m(f)(T)=
\sum_{j=0}^{m}
\overline{p^{-j}\Delta^jf(0)}\frac{T^j}{j!}
\in\mathbf F_p[T]/(T^{m+1}).
\label{eq:main:5-1:1}
\end{equation} Only factorials \(j!\) with \(j\le p-1\) are divided by; all are
units modulo \(p\).

The exact product formula \eqref{eq:product-law} implies \begin{equation}
\operatorname{Sym}_m(fg)
=\operatorname{Sym}_m(f)\operatorname{Sym}_m(g).
\label{eq:main:5-2:1}
\end{equation} Indeed, after dividing an output degree \(k\) by \(p^k\),
contributions with input degrees summing above \(k\) vanish modulo
\(p\), while those summing to \(k\) give the exponential-binomial
coefficient. Also, \begin{equation}
\operatorname{Sym}_{m-1}(\Delta f/p)
=\frac d{dT}\operatorname{Sym}_m(f).
\label{eq:main:5-3:1}
\end{equation} For \(G\in\mathbf Z_p[[X]]\), the scaling calculation \eqref{eq:main:3-5:1} gives \begin{equation}
\operatorname{Sym}_m(G(pR))=\overline{G}(T)
\pmod{T^{m+1}}.
\label{eq:main:5-4:1}
\end{equation}

\subsubsection{First macro layer}\label{first-macro-layer}

After matching numerator and denominator factors in \eqref{eq:main:4-14:1} by nonzero
residue \(r\), the numerator constants have the form \(r+p\delta_{1,r}\)
and \(r+p\delta_{2,r}\). Their shifts are \begin{equation}
\begin{array}{c|c|c}
&\text{residue range}&p\text{-shift}\\ \hline
\text{first numerator}&1\le r\le p-1-d&\alpha\\
& p-d\le r\le p-1&\alpha-1\\[1mm]
\text{second numerator}&1\le r\le d&1-\alpha\\
& d+1\le r\le p-1&-\alpha.
\end{array}
\label{eq:main:5-5:1}
\end{equation} Thus the total shift is \(+1\) for \(1\le r\le d\), zero in the
middle, and \(-1\) for \(p-d\le r\le p-1\). All \(\alpha\)-dependence
cancels.

When \(H\) is expanded as a product of factors \[
1+p\frac{\beta}{pR+r},
\] all terms involving at least two first corrections carry an
additional explicit \(p\) after division by \(H-1\), and vanish in the
first associated layer. Since every \(r\ne0\), the only inversions are
units. Therefore, through degree \(p-1\), \begin{equation}
\boxed{
\operatorname{Sym}_{p-1}(h)
=q_d(T):=
\sum_{r=1}^{d}
\left(\frac1{T+r}-\frac1{T-r}\right).}
\label{eq:main:5-6:1}
\end{equation} This formula includes \(d=0\), where the sum is empty.

\subsubsection{Macro ODE and Wilson
polynomial}\label{macro-ode-and-wilson-polynomial}

Let \begin{equation}
R_d(T)=(-1)^d\prod_{r=1}^{d}\frac{T+r}{T-r}
\in\mathbf F_p[[T]].
\label{eq:main:5-7:1}
\end{equation} Each denominator has unit constant. Logarithmic differentiation gives
the exact formal identity \begin{equation}
R_d'=R_dq_d,
\qquad R_d(0)=1.
\label{eq:main:5-8:1}
\end{equation} Applying \eqref{eq:main:5-2:1}--\eqref{eq:main:5-3:1} to \(\Delta M=pMh\), the coefficients of
\(\operatorname{Sym}_{p-1}(M)\) are determined recursively by divisions
only by \(1,\ldots,p-1\). Hence \begin{equation}
\operatorname{Sym}_{p-1}(M)=R_d(T)\pmod{T^p}.
\label{eq:main:5-9:1}
\end{equation}

Define \begin{equation}
P_d(X)=
\binom{X+d}{d}
\binom{X+p-1-d}{p-1-d}
\in\mathbf F_p[X].
\label{eq:main:5-10:1}
\end{equation} Wilson's theorem gives \begin{equation}
d!(p-1-d)!=(-1)^{d+1}\quad\text{in }\mathbf F_p.
\label{eq:main:5-11:1}
\end{equation} Using \(\prod_{r=1}^{p-1}(T-r)=T^{p-1}-1\), direct
cross-multiplication yields \begin{equation}
\boxed{P_d(T)=R_d(T)(1-T^{p-1}).}
\label{eq:main:5-12:1}
\end{equation} No polynomial value is inverted. Since \(P_d(0)=1\), \begin{equation}
R_d(T)=P_d(T)+T^{p-1}\pmod{T^p}.
\label{eq:main:5-13:1}
\end{equation} The extra \(T^{p-1}\) is essential for the exact first break.

\subsubsection{Fixed-node translation}\label{fixed-node-translation}

The local symbol is \begin{equation}
L_j(T)=
\frac{(T+j-1-d)(T+j+d)}{(T+j)^2}.
\label{eq:main:5-14:1}
\end{equation} The denominator has the unit constant \(j^2\). At a singular index, a
numerator contributes a factor \(T\); at the collision both numerators
contribute, giving \(T^2\). No singular numerator is inverted.

The Wilson polynomial satisfies the cross-multiplied shift identity \begin{equation}
\boxed{
P_d(X+1)(X+1)^2
=P_d(X)(X+d+1)(X-d).}
\label{eq:main:5-15:1}
\end{equation} Substituting \(X=T+j-1\) and dividing only by the unit \((T+j)^2\)
gives \begin{equation}
P_d(T)\prod_{j=1}^{s}L_j(T)=P_d(T+s).
\label{eq:main:5-16:1}
\end{equation} Combining \eqref{eq:main:5-13:1} and \eqref{eq:main:5-16:1}, \begin{equation}
\boxed{
\operatorname{Sym}_{p-1}(F_s)(T)
=P_d(T+s)+P_d(s)T^{p-1}
\pmod{T^p}.}
\label{eq:main:5-17:1}
\end{equation} Thus, for \(0\le j\le p-2\), \begin{equation}
p^{-j}\Delta_R^jF_s(0)
\equiv P_d^{(j)}(s)\pmod p.
\label{eq:main:5-18:1}
\end{equation} At \(j=p-1\), the leading coefficient of \(P_d\) is \[
\lambda_d=\frac1{d!(p-1-d)!}=(-1)^{d+1},
\] so \[
P_d^{(p-1)}=(p-1)!\lambda_d=(-1)^d=\varepsilon.
\] Extracting the endpoint coefficient in \eqref{eq:main:5-17:1} gives \begin{equation}
\boxed{
 p^{-(p-1)}\Delta_R^{p-1}F_s(0)
 \equiv\varepsilon-P_d(s)\pmod p.}
\label{eq:main:5-19:1}
\end{equation}

\subsubsection{Field moments and
signs}\label{field-moments-and-signs}

If \(Q\in\mathbf F_p[X]\) has degree at most \(p-2\), then \begin{equation}
\sum_{s\in\mathbf F_p}Q(s)=0.
\label{eq:main:5-20:1}
\end{equation} For \(1\le j\le p-2\), \(\deg P_d^{(j)}\le p-2\), so summing \eqref{eq:main:5-18:1}
yields \begin{equation}
\boxed{v_p(\Delta^jU_0)\ge j+1\quad(1\le j\le p-2).}
\label{eq:main:5-21:1}
\end{equation} The complete-field sum of a degree-at-most-\(p-1\) polynomial is the
negative of its leading coefficient. Hence \begin{equation}
\sum_{s\in\mathbf F_p}P_d(s)=-\lambda_d=(-1)^d=\varepsilon.
\label{eq:main:5-22:1}
\end{equation} Summing \eqref{eq:main:5-19:1} gives \begin{equation}
\boxed{
 p^{-(p-1)}\Delta^{p-1}U_0
 \equiv-\varepsilon\pmod p.}
\label{eq:main:5-23:1}
\end{equation} In particular, \begin{equation}
v_p(\Delta^{p-1}U_0)=p-1.
\label{eq:main:5-24:1}
\end{equation} This verifies the sign and proves that the tempting extension of
\eqref{eq:main:5-21:1} to \(j=p-1\) is false for every admissible parameter.

\subsubsection{Shifted block bands}\label{shifted-block-bands}

Write \[
U(R)=\sum_{k\ge0}u_k\binom Rk,
\qquad u_k=\Delta^kU_0.
\] Then \begin{equation}
\Delta^jU_R=\sum_{m\ge0}u_{m+j}\binom Rm.
\label{eq:main:5-25:1}
\end{equation} For \(1\le j\le p-2\), terms with \(m+j\le p-2\) use \eqref{eq:main:5-21:1}, and the
remaining terms use the ordinary band \eqref{eq:main:4-3:1}. Every term is in
\(p^{j+1}\mathbf Z_p\). Hence \begin{equation}
\boxed{v_p(\Delta^jU_R)\ge j+1
\quad(R\in\mathbf Z_p,\ 1\le j\le p-2).}
\label{eq:main:5-26:1}
\end{equation} For \(j=p-1\), all terms with \(m\ge1\) disappear modulo \(p\) after
division by \(p^{p-1}\), so \eqref{eq:main:5-23:1} holds at every shift \(R\).

\subsection{\texorpdfstring{The divided-power endpoint at order
\(p\)}{The divided-power endpoint at order p}}\label{the-divided-power-endpoint-at-order-p}

The plateau bootstrap needs no false extra power at \(p-1\). It needs
the nonadjacent estimate \begin{equation}
\boxed{\Delta^pU_R\in p^{p+1}\mathbf Z_p.}
\label{eq:main:6-1:1}
\end{equation}

\subsubsection{Macro endpoint}\label{macro-endpoint}

The first-layer computation \eqref{eq:main:5-6:1} is valid through degree \(p-1\). From
\eqref{eq:main:5-9:1}, \[
\operatorname{Sym}_{p-1}(M)=R_d,
\qquad
\operatorname{Sym}_{p-1}(h)=q_d.
\] Multiplicativity gives \begin{equation}
\operatorname{Sym}_{p-1}(Mh)=R_dq_d=R_d'.
\label{eq:main:6-2:1}
\end{equation} In characteristic \(p\), \begin{equation}
[T^{p-1}]R_d'=p[T^p]R_d=0.
\label{eq:main:6-3:1}
\end{equation} Since \((p-1)!\) is a unit, \eqref{eq:main:6-3:1} means that the Mahler coefficient
\[
a_{p-1}(Mh)=\Delta^{p-1}(Mh)(0)
\] has valuation at least \(p\). Taking output degree \(p-1\) in the
exact recurrence \(\Delta M=pMh\) gives \[
a_p(M)=p\,a_{p-1}(Mh),
\] so \begin{equation}
\boxed{a_p(M)\in p^{p+1}\mathbf Z_p.}
\label{eq:main:6-4:1}
\end{equation} No division by \(p\) occurs at the last step; the recurrence supplies
an additional factor \(p\).

\subsubsection{Local endpoint}\label{local-endpoint}

For each local factor \(\ell_j(R)=G_j(pR)\), write \[
G_j(X)=\sum_{m\ge0}c_{j,m}X^m\in\mathbf Z_p[[X]].
\] Then \begin{equation}
\Delta^p\ell_j(0)
=\sum_{m\ge p}c_{j,m}p^m p!S(m,p).
\label{eq:main:6-5:1}
\end{equation} Because \(v_p(p!)=1\), every summand has valuation at least \(p+1\).
Thus \begin{equation}
\boxed{a_p(\ell_j)\in p^{p+1}\mathbf Z_p.}
\label{eq:main:6-6:1}
\end{equation}

\subsubsection{\texorpdfstring{Product coefficient at output degree
\(p\)}{Product coefficient at output degree p}}\label{product-coefficient-at-output-degree-p}

Let \(f,g\in\mathcal M_p^{(0)}\), and suppose \[
a_p(f),a_p(g)\in p^{p+1}\mathbf Z_p.
\] Only input degrees \(0\le i,j\le p\) can contribute to output degree
\(p\) in \eqref{eq:product-law}.

\begin{itemize}
\tightlist
\item
  If \(i+j>p\), the input valuations already sum to at least \(p+1\).
\item
  If \(i+j=p\) with \(1\le i,j\le p-1\), the output structure constant
  is \[
  \frac{p!}{i!j!}=\binom pi,
  \] which contributes one additional factor of \(p\).
\item
  If \((i,j)=(0,p)\) or \((p,0)\), use the endpoint assumption.
\end{itemize}

Therefore \begin{equation}
a_p(fg)\in p^{p+1}\mathbf Z_p.
\label{eq:main:6-7:1}
\end{equation} Iterating \eqref{eq:main:6-7:1} in \eqref{eq:main:4-10:1}, then summing in \(s\), gives \begin{equation}
\Delta^pU_0\in p^{p+1}\mathbf Z_p.
\label{eq:main:6-8:1}
\end{equation} Finally, in \eqref{eq:main:5-25:1} with \(j=p\), the \(m=0\) term uses \eqref{eq:main:6-8:1}, while
\(m\ge1\) uses the ordinary bound \(v_p(u_{p+m})\ge p+m\ge p+1\). This
proves \eqref{eq:main:6-1:1} for every \(R\in\mathbf Z_p\).

The argument includes \(d=0\), both orientations, and the collision. All
nonunit factors were extracted in the exact block-factorization subsection before the associated-graded
or local power-series inversions were invoked.

\subsection{Exact signed Newton--Abel
identity}\label{exact-signed-newtonabel-identity}

For \(N\ge1\), set \begin{equation}
L_N=\sum_{j=0}^{N-1}(-1)^jA_j\Delta^jU_0.
\label{eq:main:7-1:1}
\end{equation} We prove \begin{equation}
\boxed{
L_N-\varepsilon
=(-1)^{N-1}p^2N^2A_N\Delta^{N-1}w_{p,1}.}
\label{eq:main:7-2:1}
\end{equation}

Define \begin{equation}
W_{N,r}=\sum_{j=r}^{N-1}\binom jrA_j,
\qquad
H_{N,r}=\frac{W_{N,r}}{A_r},
\qquad H_{N,N}=0.
\label{eq:main:7-3:1}
\end{equation} Expanding finite differences gives \begin{equation}
L_N=\sum_{r=0}^{N-1}(-1)^rW_{N,r}U_r.
\label{eq:main:7-4:1}
\end{equation}

\subsubsection{Kernel telescoper}\label{kernel-telescoper}

The exact kernel identity is \begin{equation}
\boxed{
D_{r+1}(H_{N,r}+H_{N,r+1})
=N^2A_N\binom{N-1}{r}.}
\label{eq:main:7-5:1}
\end{equation} To prove it, fix \(r\), set \(F_r=0\), and for \(j\ge r+1\) set \[
F_j=j^2A_j\binom{j-1}{r}.
\] The recurrence \begin{equation}
(j+1)^2A_{j+1}=(j+x)(j+1-x)A_j
\label{eq:main:7-6:1}
\end{equation} and Pascal's identity give \begin{equation}
F_{j+1}-F_j
=A_j\left(
(r+x)(r+1-x)\binom jr
+(r+1)^2\binom j{r+1}
\right).
\label{eq:main:7-7:1}
\end{equation} Summing from \(j=r\) to \(N-1\) produces \eqref{eq:main:7-5:1}, since \[
\frac{D_{r+1}}{A_r}=(r+x)(r+1-x),
\qquad
\frac{D_{r+1}}{A_{r+1}}=(r+1)^2.
\] The quotients by \(A_r\) are exact rational quotients. No residue
class of \(A_r\) is inverted modulo \(p\).

\subsubsection{Abel transfer}\label{abel-transfer}

The block definition and \eqref{eq:main:1-1:1} give the exact relation \begin{equation}
A_rU_r
=\varepsilon A_r+p^2(D_{r+1}w_{p,r+1}-D_rw_{p,r}),
\label{eq:main:7-8:1}
\end{equation} where the term \(D_0w_{p,0}\) is interpreted as zero. Substituting
\eqref{eq:main:7-8:1} into \eqref{eq:main:7-4:1}, the \(\varepsilon\)-part equals \(\varepsilon\),
because \[
\sum_{r=0}^{N-1}(-1)^rW_{N,r}=A_0=1.
\] The remaining terms telescope by \eqref{eq:main:7-5:1} to \[
p^2N^2A_N
\sum_{t=1}^{N}(-1)^{t-1}\binom{N-1}{t-1}w_{p,t},
\] which is exactly the right side of \eqref{eq:main:7-2:1}. The sign is \((-1)^{N-1}\);
the independent verifier checks both parities.

\subsection{\texorpdfstring{Exact valuation of
\(A_N\)}{Exact valuation of A\_N}}\label{exact-valuation-of-a_n}

Write \(x=a/b\). Since \(p\nmid b\), \begin{equation}
A_N=
\frac{
\prod_{k=0}^{N-1}(bk+a)(bk+b-a)
}{b^{2N}(N!)^2}.
\label{eq:main:8-1:1}
\end{equation} For \(q=p^e\), let \(\rho_e\in\{0,\ldots,q-1\}\) solve \[
b\rho_e+a\equiv0\pmod q.
\] The root of the other progression is \(q-1-\rho_e\), because \[
b(q-1-\rho_e)+(b-a)\equiv-(b\rho_e+a)\equiv0\pmod q.
\] Write \[
N=t_e q+s_e,
\qquad0\le s_e<q.
\] Each progression contributes \(t_e\), plus one if its root is below
\(s_e\). The two copies of \(N!\) remove exactly \(2t_e\). Therefore \begin{equation}
\boxed{
 v_p(A_N)=\sum_{e\ge1}
 \left(
 \mathbf1_{s_e>\rho_e}
 +\mathbf1_{s_e>q-1-\rho_e}
 \right).}
\label{eq:main:8-2:1}
\end{equation} If the roots collide, the two indicators are retained: they
correspond to two different numerator factors.

At each level the orientation must be recomputed. Explicitly, \begin{equation}
\{\rho_e,q-1-\rho_e\}=
\begin{cases}
\left\{\dfrac{a(q-1)}b,\dfrac{(b-a)(q-1)}b\right\},
&q\equiv1\pmod b,\\[3mm]
\left\{\dfrac{(b-a)(q+1)}b-1,
\dfrac{a(q+1)}b-1\right\},
&q\equiv-1\pmod b.
\end{cases}
\label{eq:main:8-3:1}
\end{equation} Because \(b\le p+1\), each root is at least \begin{equation}
\frac{q-p}{p+1}.
\label{eq:main:8-4:1}
\end{equation} A contributing level therefore satisfies \begin{equation}
q<(p+1)N+p.
\label{eq:main:8-5:1}
\end{equation} If \(N\) has \(\ell\) base-\(p\) digits, \eqref{eq:main:8-5:1} allows at most levels
\(1,\ldots,\ell+1\), and hence \begin{equation}
\boxed{v_p(A_N)\le2(\ell+1).}
\label{eq:main:8-6:1}
\end{equation}

\subsection{Size floors}\label{size-floors}

The bootstrap uses two elementary consequences of \eqref{eq:main:8-2:1}. They are proved
here to avoid hiding a finite threshold.

\subsubsection{\texorpdfstring{Coarse floor valid for every
\(p\ge5\)}{Coarse floor valid for every p\textbackslash ge5}}\label{coarse-floor-valid-for-every-pge5}

For every \(N\ge6\), \begin{equation}
\boxed{N\ge4+2v_p(N)+v_p(A_N).}
\label{eq:main:9-1:1}
\end{equation}

If \(N\) has at least three base-\(p\) digits, then \[
2v_p(N)+v_p(A_N)
\le2(\ell-1)+2(\ell+1)=4\ell,
\] so the right side is at most \(4\ell+4\), while \[
N\ge p^{\ell-1}\ge5^{\ell-1}\ge4\ell+4.
\]

If \(6\le N<p\), only level \(p\) can contribute: at level \(p^2\),
every root is at least \(p-1\), and the strict inequality in \eqref{eq:main:8-2:1}
excludes it. Thus \(v_p(A_N)\le2\), \(v_p(N)=0\), and \eqref{eq:main:9-1:1} follows.

Now suppose \(p\le N<p^2\). A level-\(p^3\) contribution is possible
only in the original minus orientation, and only when \[
N>p^2-p.
\] In that terminal interval, \(p\nmid N\) and \(v_p(A_N)\le6\), so the
right side of \eqref{eq:main:9-1:1} is at most \(10<N\). Outside that interval,
\(v_p(A_N)\le4\). If \(N=kp\) with \(k\ge2\), the right side is at most
\(10\le N\). If \(N=p\), then necessarily \(p\ge7\) in the range
\(N\ge6\), and \eqref{eq:main:8-2:1} gives \(v_p(A_p)\le1\), so the right side is at
most \(7\le p\). If \(p\nmid N\) and \(N\ge8\), the right side is at
most \(8\le N\). The remaining cases are \((p,N)=(5,6),(5,7)\). At each
of levels \(5\) and \(25\), at most one of the paired roots lies below
the corresponding tail, so \(v_5(A_N)\le2\); \eqref{eq:main:9-1:1} follows.

\subsubsection{\texorpdfstring{Plateau floor for
\(p\ge7\)}{Plateau floor for p\textbackslash ge7}}\label{plateau-floor-for-pge7}

For \(p\ge7\) and \(N\ge p+1\), \begin{equation}
\boxed{N\ge p-1+2v_p(N)+v_p(A_N).}
\label{eq:main:9-2:1}
\end{equation} If \(N\) has at least three base-\(p\) digits, the correction is at
most \(4\ell\), while \[
N-p+1\ge p^{\ell-1}-p+1\ge4\ell.
\] If \(p\le N<p^2\) and \(N\ge p+7\), then \(v_p(A_N)\le6\) and
\(v_p(N)\le1\), so the correction is at most \(8\le N-p+1\). For
\(N=p+3,\ldots,p+6\), the third level is excluded, \(v_p(A_N)\le4\), and
\(N-p+1\ge4\). For \(N=p+1,p+2\), at each of the first two levels at
most one paired root is below the tail; hence \(v_p(A_N)\le2\), which is
at most \(N-p+1\).

\subsection{Arbitrary-precision
anchor}\label{arbitrary-precision-anchor}

The key long anchor uses only the cited integrality, the exact identity
\eqref{eq:main:7-2:1}, and the ordinary block band.

Let \(\nu\ge1\) and \(M\ge\nu\). Choose \(t\) with \[
Q=p^t\ge M,
\qquad
2+2t\ge\nu.
\] Every \(w_{p,n}\in\mathbf Z_p\), so the finite difference
\(\Delta^{Q-1}w_{p,1}\) is integral. Also \(A_Q\in\mathbf Z_p\).
Applying \eqref{eq:main:7-2:1} at \(Q\) gives \[
L_Q\equiv\varepsilon\pmod{p^\nu}.
\] The ordinary block band gives \[
L_Q-L_M
=\sum_{k=M}^{Q-1}(-1)^kA_k\Delta^kU_0
\in p^M\mathbf Z_p
\subseteq p^\nu\mathbf Z_p.
\] Therefore \begin{equation}
\boxed{L_M\equiv\varepsilon\pmod{p^\nu}
\quad(M\ge\nu).}
\label{eq:main:10-1:1}
\end{equation} This argument neither assumes the affine theorem nor assumes any
higher difference estimate for \(w\).

\subsection{\texorpdfstring{Higher bootstrap for
\(p\ge7\)}{Higher bootstrap for p\textbackslash ge7}}\label{higher-bootstrap-for-pge7}

For \(N\ge2\), define \begin{equation}
\lambda_N=\min(N-1,p-3),
\qquad
E_N=2+\lambda_N+2v_p(N)+v_p(A_N).
\label{eq:main:11-1:1}
\end{equation} We prove \begin{equation}
L_N\equiv\varepsilon\pmod{p^{E_N}}.
\label{eq:main:11-2:1}
\end{equation} Equation \eqref{eq:main:7-2:1} then gives \begin{equation}
v_p(\Delta^{N-1}w_{p,1})\ge\lambda_N.
\label{eq:main:11-3:1}
\end{equation} No denominator is divided modulo \(p\); valuations are compared on
the exact product in \eqref{eq:main:7-2:1}.

\subsubsection{\texorpdfstring{Lengths
\(2\le N\le p-2\)}{Lengths 2\textbackslash le N\textbackslash le p-2}}\label{lengths-2le-nle-p-2}

Here \[
E_N=N+1+v_p(A_N)\le p+1,
\] because only the first root level contributes and \(v_p(A_N)\le2\).
Put \(M=E_N\) in \eqref{eq:main:10-1:1}. For \(N\le k\le p-2\), the denominators in \[
\frac{A_{k+1}}{A_k}
=\frac{(k+x)(k+1-x)}{(k+1)^2}
\] are units, so \(v_p(A_k)\ge v_p(A_N)\). The tail from \(L_N\) to
\(L_M\) has only three possible kinds of terms:

\begin{itemize}
\tightlist
\item
  \(k\le p-2\): the extra band gives valuation at least
  \(v_p(A_N)+k+1\ge E_N\);
\item
  \(k=p-1\): the ordinary band gives at least \(v_p(A_N)+p-1\ge E_N\);
\item
  \(k=p\): this can occur only when \(E_N=p+1\), and the endpoint gives
  valuation at least \(p+1=E_N\).
\end{itemize}

Thus the tail lies in \(p^{E_N}\mathbf Z_p\), proving \eqref{eq:main:11-2:1}.

\subsubsection{\texorpdfstring{Length
\(N=p-1\)}{Length N=p-1}}\label{length-np-1}

Here \[
E_N=p-1+v_p(A_N)\le p+1.
\] The \(k=p-1\) term has exactly the required lower bound from the
ordinary band, and an optional \(k=p\) term is covered by the endpoint.
Compare with \eqref{eq:main:10-1:1} at \(M=E_N\).

\subsubsection{\texorpdfstring{Length
\(N=p\)}{Length N=p}}\label{length-np}

At the first root level the tail is zero. At level \(p^2\), the two
roots sum to \(p^2-1\), so they cannot both be below \(p\); higher
levels do not contribute. Hence \[
v_p(A_p)\le1.
\] Now \[
E_p=p+1+v_p(A_p)\le p+2.
\] The \(k=p\) endpoint term has valuation at least
\(v_p(A_p)+p+1=E_p\). If the tail also contains \(k=p+1\), then
\(v_p(A_{p+1})\ge v_p(A_p)\) because the denominator \((p+1)^2\) is a
unit; the ordinary block band gives the required valuation.

\subsubsection{\texorpdfstring{Lengths
\(N\ge p+1\)}{Lengths N\textbackslash ge p+1}}\label{lengths-nge-p1}

The plateau size floor \eqref{eq:main:9-2:1} says exactly that \[
N\ge E_N.
\] Apply the long anchor \eqref{eq:main:10-1:1} directly with \(M=N\) and \(\nu=E_N\).

Combining the four cases proves \begin{equation}
\boxed{v_p(\Delta^jw_{p,1})\ge\min(j,p-3)
\quad(j\ge1,\ p\ge7).}
\label{eq:main:11-4:1}
\end{equation}

\subsection{\texorpdfstring{Conceptual \(p=5\)
closure}{Conceptual p=5 closure}}\label{conceptual-p5-closure}

For \(p=5\) we argue directly. Define \begin{equation}
\lambda_N=\min(N-1,2),
\qquad
E_N=2+\lambda_N+2v_5(N)+v_5(A_N).
\label{eq:main:12-1:1}
\end{equation}

For \(N=2,3,4\), only level \(5\) can contribute to \(v_5(A_N)\); thus
\(v_5(A_N)\le2\), and the valuations are nondecreasing as \(k\) advances
below \(5\), because all intervening factorial denominators are units.

\begin{itemize}
\tightlist
\item
  \textbf{\(N=2\):} \(E_2=3+v_5(A_2)\le5\). Tail orders \(k=2,3\) use
  the extra band; an optional \(k=4\) term uses the ordinary order-4
  band. Each reaches precision \(E_2\).
\item
  \textbf{\(N=3\):} \(E_3=4+v_5(A_3)\le6\). Order \(3\) uses the extra
  band, order \(4\) the ordinary band, and an optional order \(5\) term
  uses \(\Delta^5U_0\in5^6\mathbf Z_5\).
\item
  \textbf{\(N=4\):} \(E_4=4+v_5(A_4)\le6\). Order \(4\) reaches the
  target using the ordinary band, and an optional order \(5\) term uses
  the endpoint.
\end{itemize}

For \(N=5\), the first-level tail is zero. At level \(25\), the paired
roots sum to \(24\), so at most one is below \(5\); hence
\(v_5(A_5)\le1\). Thus \[
E_5=6+v_5(A_5)\le7.
\] The order-5 term has valuation at least \(v_5(A_5)+6=E_5\). If
\(E_5=7\), the order-6 term also occurs; the denominator in \(A_6/A_5\)
is \(6^2\), a 5-adic unit, so \(v_5(A_6)\ge v_5(A_5)\), and the ordinary
order-6 band reaches 7.

For every \(N\ge6\), \(\lambda_N=2\), so \[
E_N=4+2v_5(N)+v_5(A_N).
\] The coarse size floor \eqref{eq:main:9-1:1} gives \(N\ge E_N\), and the long anchor
applies directly.

Therefore \begin{equation}
\boxed{v_5(\Delta^jw_{5,1})\ge\min(j,2)\quad(j\ge1).}
\label{eq:main:12-2:1}
\end{equation} This proof is uniform in the parameter and independent of the affine
theorem.

\subsection{Shift propagation and the full
hierarchy}\label{shift-propagation-and-the-full-hierarchy}

Let \(E\) be the shift operator. Since \(E=1+\Delta\), for every
sequence and integers \(n\ge1,j\ge0\), \begin{equation}
\Delta^jw_{p,n}
=E^{n-1}\Delta^jw_{p,1}
=\sum_{r=0}^{n-1}\binom{n-1}{r}\Delta^{j+r}w_{p,1}.
\label{eq:main:13-1:1}
\end{equation} Each term on the right has valuation at least \[
\min(j+r,p-3)\ge\min(j,p-3).
\] Combining the long-anchor and small-prime arguments proves the plateau \eqref{eq:main:1-2:1} for every
\(n\).

The exact finite Newton expansion is \begin{equation}
w_{p,n}
=\sum_{j=0}^{n-1}\binom{n-1}{j}\Delta^jw_{p,1}.
\label{eq:main:13-2:1}
\end{equation} Fix \(1\le h\le p-3\). Every term with \(j\ge h\) has valuation at
least \(h\), so truncating \eqref{eq:main:13-2:1} proves \eqref{eq:main:1-3:1}. In particular, the
affine law \eqref{eq:main:1-5:1} is the \(h=2\) instance of the hierarchy.

\section{Explicit determination of the
slope}\label{explicit-determination-of-the-slope}

The preceding argument proves the affine law and the integrality of
\(c_{p,x}\). We now compute \(c_{p,x}\bmod p\). The canonical node \(d\)
and sign \(\varepsilon=(-1)^d\) are those used above.

\subsection{Exact c--Mahler identity}\label{exact-cmahler-identity}

Put \[
u_j=\Delta^jU_0.
\] The exact signed Newton--Abel identity of Section~\ref{exact-signed-newtonabel-identity} reads \begin{equation}
\sum_{j=0}^{N-1}(-1)^jA_j u_j-\varepsilon
=(-1)^{N-1}p^2N^2A_N\Delta^{N-1}w_{p,1}.
\label{eq:main:4-1:2}
\end{equation} For \(N=1\), \begin{equation}
U_0-\varepsilon=p^2A_1w_{p,1}.
\label{eq:main:4-2:2}
\end{equation} For \(N=2\), using \(\Delta w_{p,1}=pc_{p,x}\), \[
U_0-A_1\Delta U_0-\varepsilon=-4p^3A_2c_{p,x}.
\] Hence the required identity is exact: \begin{equation}
\boxed{
4p^3A_2c_{p,x}=\varepsilon-U_0+A_1\Delta U_0.}
\label{eq:main:4-3:2}
\end{equation} No modular inverse of \(A_2\) appears. This matters at \(d=0\) and
\(d=1\), where \(A_2\) may be nonunit.

Comparing \eqref{eq:main:4-1:2} for \(N=2\) and \(N=3\) gives \begin{equation}
A_2u_2=4p^2A_2\Delta w_{p,1}+9p^2A_3\Delta^2w_{p,1}.
\label{eq:main:4-4:2}
\end{equation} The exact quotient \[
\frac{A_3}{A_2}=\frac{(x+2)(3-x)}9
\] is in \(\mathbf Z_p\) for \(p>3\). By \eqref{eq:main:1-2:1}, the last term after
exact cancellation of \(A_2\) lies in \(p^4\mathbf Z_p\). Therefore \begin{equation}
\boxed{
u_2=\Delta^2U_0\equiv4p^3c_{p,x}\pmod{p^4}.}
\label{eq:main:4-5:2}
\end{equation} This short bridge is uniform across every singular stratum.

\subsection{Canonical base value \texorpdfstring{$w_{p,1}\bmod p$}{w(p,1) mod p}}\label{canonical-base-value}

Define the polynomial \begin{equation}
\mathscr S_p(Z)=\sum_{k=0}^{p-1}
\frac{(Z)_k(1-Z)_k}{(k!)^2}.
\label{eq:main:5-1:2}
\end{equation} For \(0\le m\le p-1\), terminating Chu--Vandermonde \cite{AAR99} and the symmetry
\(Z\leftrightarrow1-Z\) give the exact values \begin{equation}
\mathscr S_p(-m)=\mathscr S_p(p-m)=(-1)^m.
\label{eq:main:5-2:2}
\end{equation} The equality at two lifts of the same residue also gives
\(\mathscr S_p'(-m)\equiv0\pmod p\). Since \(\deg\mathscr S_p\le2p-2\),
Hermite interpolation over \(\mathbf F_p\) yields \begin{equation}
\mathscr S_p(Z)\equiv
\sum_{r=0}^{p-1}(-1)^r
\left(1-(Z+r)^{p-1}\right)^2\pmod p.
\label{eq:main:5-3:2}
\end{equation} Put \(\Phi_d(T)=\mathscr S_p(-d+T)\). The quadratic coefficient in
\eqref{eq:main:5-3:2} is \begin{equation}
\frac{\Phi_d''(0)}2
\equiv\sum_{r\ne d}\frac{(-1)^r}{(r-d)^2}
=-\varepsilon\,2\sum_{k=1}^{d}\frac{(-1)^{k+1}}{k^2}.
\label{eq:main:5-4:2}
\end{equation} This includes \(d=0\) and the collision \(d=(p-1)/2\).

Because \(\Phi_d(0)=\Phi_d(p)=\varepsilon\), monic division gives \begin{equation}
\Phi_d(T)-\varepsilon=T(T-p)\Psi_d(T),
\qquad \Psi_d(T)\in\mathbf Z_p[T].
\label{eq:main:5-5:2}
\end{equation} Since \(\Phi_d(p\alpha)=S_p(x)\) and \(A_1=x(1-x)=\alpha(1-\alpha)\),
\begin{equation}
w_{p,1}=-\Psi_d(p\alpha).
\label{eq:main:5-6:2}
\end{equation} Moreover, \begin{equation}
\Psi_d(0)=-\frac{\Phi_d'(0)}p
\equiv\frac{\Phi_d''(0)}2\pmod p,
\label{eq:main:5-7:2}
\end{equation} where the congruence follows by expanding \(\Phi_d(p)=\Phi_d(0)\).
Combining \eqref{eq:main:5-4:2}--\eqref{eq:main:5-7:2} proves \begin{equation}
\boxed{
w_{p,1}(x)\equiv
\varepsilon\,2\sum_{k=1}^{d}\frac{(-1)^{k+1}}{k^2}
\pmod p.}
\label{eq:main:5-8:2}
\end{equation}

\subsection{Second associated layer and explicit slope}\label{sec:second-layer-summary}

Appendix~\ref{app:second-layer} carries out the complete second-layer
calculation, including:
\begin{enumerate}
\item the deficit-one correction in the normalized Mahler product;
\item the second scaling correction for $h(pR)$;
\item exact extraction and second-order expansion of the macro singular factors;
\item the division-free macro recurrence;
\item the second-order lift of every local factor;
\item propagation and telescoping of the $C_d$ correction;
\item the complete $p$-block cancellations in degree two;
\item the adjacent-node recurrence and Bernoulli boundary value.
\end{enumerate}
The result of that calculation is
\begin{equation}
 4c_{p,x}\equiv
 \frac1p\sum_{s=0}^{p-1}\mathcal H_{d,s}''(0)
 \pmod p,
\label{eq:second-layer-node-functional}
\end{equation}
where
\begin{equation}
 \mathcal H_{d,s}(T)=
 (-1)^d\prod_{r=1}^{d}\frac{T+r}{T-r}
 \frac{(T-d)_s(T+d+1)_s}{(T+1)_s^2}.
\label{eq:main:6-2:2}
\end{equation}
The right side of \eqref{eq:second-layer-node-functional} depends only on
the canonical node \(d\).  We therefore define
\[
 c_{p,d}\in\mathbf F_p
\]
to be the common residue class \(c_{p,x}\bmod p\) for every admissible
parameter having canonical node \(d\).  Every node occurs: for
\(0\le d\le(p-1)/2\) the fraction \((d+1)/(p+1)\), in lowest terms, is an
admissible parameter with canonical node \(d\).  Its independence of the lift
\(\alpha\) and of the two congruence orientations is proved by the
complete-block cancellation in Appendix~\ref{app:second-layer}, before
the following recurrence is used.

An exact adjacent-node telescope gives
\begin{equation}
 c_{p,d}+c_{p,d-1}
 \equiv-\frac{4H_d-2/d}{d^2}\pmod p,
\label{eq:main:6-3:2}
\end{equation}
and the boundary calculation gives
\begin{equation}
 c_{p,0}\equiv\frac{H_{p-1}}{p^2}
 \equiv-\frac13B_{p-3}\pmod p.
\label{eq:main:6-4:2}
\end{equation}
Solving \eqref{eq:main:6-3:2} from \eqref{eq:main:6-4:2} yields the explicit formula \eqref{eq:main:1-6:1}.

\section{Completion of the main
theorem}\label{completion-of-the-main-theorem}

The affine congruence \eqref{eq:main:1-5:1} was proved in the Newton-hierarchy part.
The explicit slope formula \eqref{eq:main:1-6:1} follows from the recurrence in the
second associated layer and the boundary value. Formula \eqref{eq:main:1-7:1} is the
first canonical value computed in the canonical-base-value subsection. This completes the proof of the main theorem.

\section{Quantifier remark and exact
counterexample}\label{quantifier-remark-and-exact-counterexample}

The theorem uses a parameter-indexed slope \(c_{p,x}\). If Sun's phrase
``depending only on \(p\)'\,' is interpreted globally across all
admissible parameters, that stronger reading is false. At \(p=5\), exact
arithmetic gives \[
\frac{w_{5,2}(1/2)-w_{5,1}(1/2)}5
=-\frac{8309525}{805306368}\equiv0\pmod5,
\] whereas \[
\frac{w_{5,2}(1/6)-w_{5,1}(1/6)}5
=-\frac{582748909792220141}{58966523321335676928}
\equiv3\pmod5.
\] Thus a single slope common to all parameters does not exist. The
fixed-parameter interpretation, in which the slope is independent of
\(n\) after \(x\) has been fixed, is exactly the theorem proved above.

\section{Logical dependency and
non-circularity}\label{logical-dependency-and-non-circularity}

The proof has the following acyclic dependency structure.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Exact block factorization and singular-factor extraction imply the
  ordinary Mahler bound for \(U_R\).
\item
  The associated-graded Wilson-polynomial argument gives the extra block
  band and the order-\(p\) endpoint.
\item
  The block relation and kernel telescoper give the exact signed
  Newton--Abel identity.
\item
  Paired-residue counting gives the exact valuation of \(A_N\) and the
  size floors.
\item
  Guo--Ni integrality, the ordinary block band, and the signed identity
  give the arbitrary-precision anchor.
\item
  The anchor, the extra band, the endpoint, and the size floors give the
  finite-difference plateau for \(w_{p,n}\).
\item
  The finite Newton expansion gives the affine congruence.
\item
  The exact \(c\)-Mahler identity and the second associated-graded block
  symbol give the explicit formula for \(c_{p,x}\).
\end{enumerate}

At no point is the affine congruence used to prove an input to itself.
Every nonunit singular factor is extracted before any modular inversion;
all other quotients by \(A_r\) occur only inside exact rational
identities.

\clearpage
\appendix
\section{Complete second associated-graded calculation}\label{app:second-layer}

This appendix carries out the second associated-graded calculation in full.  Throughout this appendix,
\[
 z=-d+p\alpha,\qquad 0\le d\le \frac{p-1}{2},\qquad \alpha\in\Zloc,
\]
and all rational functions in the auxiliary variable $T$ are expanded in $\Zloc[[T]]$ only after every denominator has been shown to have $p$-adic-unit constant term.  At a collision of the two singular numerator indices, the two factors are extracted separately and counted with multiplicity.

\subsection{Truncated normalized Mahler transform}

Fix $0\le m\le p-3$.  For
\[
 f(R)=\sum_{j\ge0} a_j(f)\binom Rj,\qquad a_j(f)=\Delta^j f(0),
\]
define
\begin{equation}
 \mathcal N_m(f)(T)=\sum_{j=0}^{m}
 \frac{a_j(f)}{p^j}\frac{T^j}{j!}
 \in \Zp[T]/(T^{m+1}).
\label{eq:sl:b-1:1}
\end{equation}
Since $m\le p-3$, every $j!$ occurring in \eqref{eq:sl:b-1:1} is a $p$-adic unit.  We suppress the subscript $m$ when no confusion is possible.  A congruence
\[
 F\equiv G\pmod{p^2,T^{m+1}}
\]
means coefficientwise congruence modulo $p^2$ in degrees $0,\dots,m$.

The exact Mahler-basis product is
\begin{equation}
 \binom Ri\binom Rj=
 \sum_{k=\max(i,j)}^{i+j}
 \frac{k!}{(k-i)!(k-j)!(i+j-k)!}\binom Rk.
\label{eq:sl:b-2:1}
\end{equation}
For a contribution to output degree $k$, put $r=i+j-k$.  After dividing by the normalizing factor $p^k$, that contribution carries $p^r$.  The deficit-zero part gives the ordinary product.  For deficit one, $k=i+j-1$ and the structure constant becomes $ij$.  Hence
\begin{equation}
 \boxed{
 \mathcal N(fg)=\mathcal N(f)\mathcal N(g)
 +pT\mathcal N'(f)\mathcal N'(g)
 \pmod{p^2,T^{m+1}}.}
\label{eq:sl:b-3:1}
\end{equation}
Every deficit $r\ge2$ contributes a multiple of $p^2$.

If $f(R)=h(pR)$ and $h(X)=\sum_{n\ge0}c_nX^n$, then
\[
 \frac{\Delta^j f(0)}{p^j j!}
 =\sum_{r\ge0} c_{j+r}p^r S(j+r,j),
\]
where $S(n,j)$ is a Stirling number of the second kind.  Modulo $p^2$ only $r=0,1$ survive, and $S(j+1,j)=\binom{j+1}{2}$.  Therefore
\begin{equation}
 \boxed{
 \mathcal N(h(pR))(T)=h(T)+\frac p2T h''(T)
 \pmod{p^2,T^{m+1}}.}
\label{eq:sl:b-4:1}
\end{equation}
Finally, direct shifting of Mahler coefficients gives
\begin{equation}
 \boxed{
 \mathcal N_{m-1}(\Delta f/p)=\mathcal N_m(f)'.}
\label{eq:sl:b-5:1}
\end{equation}
The right-hand side has one fewer available top coefficient, exactly as required by the truncation.

\subsection{Exact macro singular extraction}

Let
\[
 M(R)=\frac{A_{pR}(z)}{A_R(z)}.
\]
In the exact ratio $M(R+1)/M(R)$, the nonunit numerator factors occur at $j=d+1$ and $j=p-d$, while the nonunit denominator factor occurs at $j=p$.  Extract
\[
 p(R+\alpha),\qquad p(R+1-\alpha),\qquad p^2(R+1)^2
\]
before any expansion.  These factors cancel the external factors exactly, leaving, with $X=pR$,
\begin{equation}
 Q_\alpha(X)=
 \frac{
 \displaystyle
 \prod_{\substack{1\le j\le p\\j\ne d+1}}
 (X+j-1-d+p\alpha)
 \prod_{\substack{1\le j\le p\\j\ne p-d}}
 (X+j+d-p\alpha)
 }{
 \displaystyle\prod_{j=1}^{p-1}(X+j)^2
 }.
\label{eq:sl:b-6:1}
\end{equation}
All remaining denominator constants are $p$-adic units.  Reorder the factors by their nonzero residue $r\in\{1,\dots,p-1\}$:
\begin{equation}
 Q_\alpha(X)=\prod_{r=1}^{p-1}
 \left(1+\frac{p\delta_{1,r}}{X+r}\right)
 \left(1+\frac{p\delta_{2,r}}{X+r}\right),
\label{eq:sl:b-7:1}
\end{equation}
where
\begin{equation}
 (\delta_{1,r},\delta_{2,r})=
 \begin{cases}
 (\alpha,1-\alpha),&1\le r\le d,\\
 (\alpha,-\alpha),&d+1\le r\le p-1-d,\\
 (\alpha-1,-\alpha),&p-d\le r\le p-1.
 \end{cases}
\label{eq:sl:b-8:1}
\end{equation}
Put
\[
 \beta_r=\delta_{1,r}+\delta_{2,r},\qquad
 \gamma_r=\delta_{1,r}\delta_{2,r}.
\]
Thus $\beta_r$ equals $1,0,-1$ on the three intervals, while $\gamma_r$ equals
\[
 \alpha(1-\alpha),\qquad -\alpha^2,
 \qquad \alpha(1-\alpha),
\]
respectively.  Define
\[
 \widetilde q(X)=\sum_{r=1}^{p-1}\frac{\beta_r}{X+r}.
\]
Expanding the finite product \eqref{eq:sl:b-7:1} through $p^2$ gives
\begin{equation}
 \boxed{
 Q_\alpha(X)=1+p\widetilde q(X)
 +p^2\left[
 \frac12\widetilde q(X)^2+
 \sum_{r=1}^{p-1}
 \frac{\gamma_r-\beta_r^2/2}{(X+r)^2}
 \right]
 \pmod{p^3}.}
\label{eq:sl:b-9:1}
\end{equation}
No logarithm is used in this expansion.

For $1\le u\le d$,
\begin{equation}
 \frac1{T+p-u}=\frac1{T-u}-\frac p{(T-u)^2}\pmod{p^2}.
\label{eq:sl:b-10:1}
\end{equation}
Hence
\begin{equation}
 \widetilde q(T)=q_d(T)+p\sum_{u=1}^{d}\frac1{(T-u)^2}
 \pmod{p^2},
\label{eq:sl:b-11:1}
\end{equation}
where
\begin{equation}
 q_d(T)=\sum_{u=1}^{d}
 \left(\frac1{T+u}-\frac1{T-u}\right).
\label{eq:sl:b-12:1}
\end{equation}
Set
\begin{equation}
 E(T)=\sum_{r=1}^{p-1}\frac1{T+r},\qquad
 C_d(T)=\sum_{r=d+1}^{p-1-d}\frac1{T+r},
\label{eq:sl:b-13:1}
\end{equation}
and
\begin{equation}
 A_d(T)=-\alpha(1-\alpha)E(T)+\alpha C_d(T).
\label{eq:sl:b-14:1}
\end{equation}
The middle sum in \eqref{eq:sl:b-13:1} is empty in the collision case.

\subsection{The macro driving term}

Define
\[
 h(R)=\frac{Q_\alpha(pR)-1}{p}.
\]
Then
\begin{equation}
 \boxed{
 \mathcal N(h)=q_d+p r_d\pmod{p^2},}
\label{eq:sl:b-15:1}
\end{equation}
where
\begin{equation}
 \boxed{
 r_d=\frac12(q_d'+q_d^2)+\frac T2q_d''+A_d'.}
\label{eq:sl:b-16:1}
\end{equation}
Indeed, divide the finite product expansion by $p$, apply the scaling
formula, and use the upper-residue replacement.  After the universal
terms $\tfrac12q_d^2$ and $\tfrac T2q_d''$ have been separated, the
coefficient of each squared denominator is as follows.  In the upper
interval we write $r=p-u$, so the denominator is represented by
$(T-u)^2$.
\begin{equation}
\begin{array}{c|c|c|c|c}
\text{interval}&\text{denominator}&
\gamma_r-\beta_r^2/2&\text{residue correction}&\text{total}\\
\hline
1\le u\le d&(T+u)^2&
\alpha(1-\alpha)-\tfrac12&0&
\alpha(1-\alpha)-\tfrac12\\
 d+1\le r\le p-1-d&(T+r)^2&
-\alpha^2&0&-\alpha^2\\
 r=p-u,\ 1\le u\le d&(T-u)^2&
\alpha(1-\alpha)-\tfrac12&1&
\alpha(1-\alpha)+\tfrac12
\end{array}
\label{eq:sl:b-interval:1}
\end{equation}
The first and third rows are exactly the coefficients of
\[
 \frac12q_d'(T)+[-\alpha(1-\alpha)E(T)]',
\]
while the middle row is
\[
 \alpha(1-\alpha)-\alpha=-\alpha^2,
\]
namely the middle coefficient of
$[-\alpha(1-\alpha)E(T)+\alpha C_d(T)]'$.  Thus the complete
squared-denominator contribution is
\[
 \frac12q_d'+A_d'.
\]
Together with $\tfrac12q_d^2$ and the scaling term
$\tfrac T2q_d''$, this gives the displayed formula for $r_d$
coefficient by coefficient in $\Zloc[[T]]$.

\subsection{Division-free integration of the macro recurrence}

The exact recurrence is
\[
 \Delta M=pMh.
\]
Applying \eqref{eq:sl:b-5:1} gives
\begin{equation}
 \mathcal N(M)'=\mathcal N(Mh).
\label{eq:sl:b-17:1}
\end{equation}
Write
\[
 \mathcal N(M)=R_d+pY\pmod{p^2},
\]
where
\begin{equation}
 R_d(T)=(-1)^d\prod_{r=1}^{d}\frac{T+r}{T-r}.
\label{eq:sl:b-18:1}
\end{equation}
Since $R_d'=R_dq_d$, formulas \eqref{eq:sl:b-3:1} and \eqref{eq:sl:b-15:1} imply
\begin{equation}
 Y'=Yq_d+R_dr_d+TR_d'q_d'.
\label{eq:sl:b-19:1}
\end{equation}
The solution satisfying $Y(0)=0$ is
\begin{equation}
 \boxed{
 Y=\frac T2R_d''+R_dA_d.}
\label{eq:sl:b-20:1}
\end{equation}
To verify it, use
\[
 R_d''=R_d(q_d'+q_d^2)
\]
and differentiate \eqref{eq:sl:b-20:1}; substitution of \eqref{eq:sl:b-16:1} gives \eqref{eq:sl:b-19:1} term by term.  At $T=0$, $R_d(0)=1$, $E(0)\equiv0\pmod p$, and the terms of $C_d(0)$ cancel under $r\leftrightarrow p-r$, so $A_d(0)\equiv0\pmod p$.  In the truncated range $0,\dots,p-3$, coefficient integration divides only by $1,\dots,p-2$, all $p$-adic units; hence the solution is unique.  Consequently
\begin{equation}
 \boxed{
 \mathcal N(M)=R_d+p\left[
 \frac T2R_d''+R_d\{-\alpha(1-\alpha)E+\alpha C_d\}
 \right]
 \pmod{p^2}.}
\label{eq:sl:b-21:1}
\end{equation}

\subsection{Second-order lift of the local factors}

For $1\le j\le p-1$, put
\[
 \ell_j(R)=
 \frac{(pR+j-1-d+p\alpha)(pR+j+d-p\alpha)}{(pR+j)^2},
\]
and
\begin{equation}
 L_j(T)=\frac{(T+j-1-d)(T+j+d)}{(T+j)^2}.
\label{eq:sl:b-22:1}
\end{equation}
The denominator has unit constant $j$.  The numerator expands exactly as
\[
 \begin{aligned}
 &(X+j-1-d+p\alpha)(X+j+d-p\alpha)\\
 &\qquad=(X+j-1-d)(X+j+d)
 +p\alpha(2d+1)-p^2\alpha^2.
 \end{aligned}
\]
Thus the first correction in the variable $X$ is
\[
 p\alpha\frac{2d+1}{(X+j)^2}.
\]
Applying the scaling correction \eqref{eq:sl:b-4:1} gives
\begin{equation}
 \boxed{
 \mathcal N(\ell_j)=L_j+p\left[
 \frac T2L_j''+\alpha\frac{2d+1}{(T+j)^2}
 \right]\pmod{p^2}.}
\label{eq:sl:b-23:1}
\end{equation}

\subsection{Product propagation and the \texorpdfstring{$C_d$}{C-d} telescope}

Suppose
\[
 \mathcal N(f)=F+p\left(\frac T2F''+FA\right),\qquad
 \mathcal N(g)=G+p\left(\frac T2G''+GB\right)
 \pmod{p^2}.
\]
Using the deficit-one term in \eqref{eq:sl:b-3:1},
\begin{equation}
 \begin{aligned}
 \mathcal N(fg)
 &=FG+p\left[
 \frac T2(F''G+FG'')+FG(A+B)+TF'G'
 \right]\\
 &=FG+p\left[
 \frac T2(FG)''+FG(A+B)
 \right]\pmod{p^2}.
 \end{aligned}
\label{eq:sl:b-24:1}
\end{equation}
Thus the universal scaling terms and the deficit-one overlap combine exactly into $T(FG)''/2$.

In $\mathbf F_p(T)$,
\begin{equation}
 \boxed{
 C_d(X+1)-C_d(X)=
 \frac{2d+1}{(X-d)(X+d+1)}.}
\label{eq:sl:b-25:1}
\end{equation}
This is the endpoint difference of the finite sum \eqref{eq:sl:b-13:1}.
The form used in the induction is the following cross-multiplied identity in
$\mathbf F_p(T)$:
\begin{equation}
 \boxed{
 \frac{\alpha(2d+1)}{(T+j)^2}
 =L_j(T)\,\alpha\{C_d(T+j)-C_d(T+j-1)\}.}
\label{eq:sl:ring-safe-telescope}
\end{equation}
Indeed, substitute $X=T+j-1$ in \eqref{eq:sl:b-25:1} and use
\eqref{eq:sl:b-22:1}.  No inverse of $L_j(T)$ is taken.  This matters at
$j=d+1$ and, when $d>0$, at $j=p-d$, where $L_j(0)=0$ in $\mathbf F_p$;
in the collision case these two indices coincide.  After multiplication by
the preceding product $\mathcal H_{d,j-1}$, the right-hand side of
\eqref{eq:sl:ring-safe-telescope} is
$\mathcal H_{d,j}\alpha\{C_d(T+j)-C_d(T+j-1)\}$, which is the form that
produces the telescope.

Define
\begin{equation}
 \mathcal H_{d,s}(T)=
 R_d(T)\prod_{j=1}^{s}L_j(T)
 =R_d(T)\frac{(T-d)_s(T+d+1)_s}{(T+1)_s^2}.
\label{eq:sl:b-26:1}
\end{equation}
Modulo $p$ one has the exact formal-series identity
\begin{equation}
 \mathcal H_{d,s}(T)=
 \frac{P_d(T+s)}{1-T^{p-1}},
 \qquad
 P_d(X)=\binom{X+d}{d}
 \binom{X+p-1-d}{p-1-d}.
\label{eq:sl:b-27:1}
\end{equation}
For the degrees used below, this may be replaced by $P_d(T+s)$.  Set
\begin{equation}
 G_d(X)=P_d(X)C_d(X)\in\mathbf F_p[X].
\label{eq:sl:b-28:1}
\end{equation}
Every apparent pole cancels because $P_d(-r)=0$ for each denominator $X+r$ occurring in $C_d$; hence $\deg G_d\le p-2$.
Here and below $C_d(T+s)$ is used as a rational function in
$\mathbf F_p(T)$; it is never expanded by itself as a formal power series.
The expression that enters $\mathbf F_p[[T]]$ is the pole-free product
\begin{equation}
 \boxed{
 \mathcal H_{d,s}(T)C_d(T+s)
 =\frac{G_d(T+s)}{1-T^{p-1}},}
\label{eq:sl:pole-free-product}
\end{equation}
whose denominator has constant term $1$.

\begin{lemma}[Closed correction after $s$ local factors]\label{lem:second-layer-induction}
For $0\le s\le p-1$, put
\[
 \mathscr A_s(T)=-\alpha(1-\alpha)E(T)+\alpha C_d(T+s).
\]
The notation $\mathscr A_s$ is rational shorthand: in the congruence
below it occurs only through the regular product
$\mathcal H_{d,s}\mathscr A_s$, interpreted using
\eqref{eq:sl:pole-free-product}.  Then
\begin{equation}
 \mathcal N_{p-3}(F_s)(T)
 \equiv
 \mathcal H_{d,s}(T)+p\left[
 \frac T2\mathcal H_{d,s}''(T)+
 \mathcal H_{d,s}(T)\mathscr A_s(T)
 \right]
 \pmod{p^2,T^{p-2}}.
\label{eq:sl:b-ind:1}
\end{equation}
\end{lemma}

\begin{proof}
For $s=0$, this is the macro formula, because
$\mathcal H_{d,0}=R_d$ and
$\mathscr A_0=-\alpha(1-\alpha)E+\alpha C_d$.
Assume the formula at $s$.  Multiply it by the lifted factor
$\ell_{s+1}$ from \eqref{eq:sl:b-23:1}.  Using the product formula
\eqref{eq:sl:b-24:1} before any relative division gives
\begin{align}
 \mathcal N_{p-3}(F_s\ell_{s+1})(T)
 \equiv{}&\mathcal H_{d,s}L_{s+1}\notag\\
 &+p\Bigg[
 \frac T2(\mathcal H_{d,s}L_{s+1})''
 +\mathcal H_{d,s}L_{s+1}\mathscr A_s
 +\mathcal H_{d,s}\frac{\alpha(2d+1)}{(T+s+1)^2}
 \Bigg]
 \pmod{p^2,T^{p-2}}.
\label{eq:sl:ring-safe-induction-step}
\end{align}
The last term is transformed by the ring-safe identity
\eqref{eq:sl:ring-safe-telescope}, with $j=s+1$:
\begin{align}
 \mathcal H_{d,s}\frac{\alpha(2d+1)}{(T+s+1)^2}
 ={}&\mathcal H_{d,s}L_{s+1}\,
 \alpha\{C_d(T+s+1)-C_d(T+s)\}\notag\\
 ={}&\mathcal H_{d,s+1}\,
 \alpha\{C_d(T+s+1)-C_d(T+s)\}.
\label{eq:sl:ring-safe-local-increment}
\end{align}
Since $\mathcal H_{d,s}L_{s+1}=\mathcal H_{d,s+1}$ and
\[
 \mathscr A_s+
 \alpha\{C_d(T+s+1)-C_d(T+s)\}=\mathscr A_{s+1},
\]
substitution in \eqref{eq:sl:ring-safe-induction-step} gives exactly the
asserted formula at $s+1$.  At no stage is $L_{s+1}(T)$ inverted.  The
apparently rational $C_d$ terms occur only in the pole-free products
specified in \eqref{eq:sl:pole-free-product}.
\end{proof}

Using
$\mathcal H_{d,s}=P_d(T+s)/(1-T^{p-1})$ and retaining only degrees at
most $p-3$, the lemma becomes the complete fixed-node formula
\begin{equation}
 \boxed{
 \begin{aligned}
 \mathcal N_{p-3}(F_s)(T)
 \equiv{}&\mathcal H_{d,s}(T)\\
 &+p\left[
 \frac T2\mathcal H_{d,s}''(T)
 -\alpha(1-\alpha)P_d(T+s)E(T)
 +\alpha G_d(T+s)
 \right]\\[-2pt]
 &\hspace{24mm}\pmod{p^2,T^{p-2}}.
 \end{aligned}}
\label{eq:sl:b-29:1}
\end{equation}

\subsection{Complete-block cancellation in degree two}

In $\mathbf F_p[[T]]$,
\begin{equation}
 E(T)=\sum_{r=1}^{p-1}\frac1{T+r}
 =\frac{T^{p-2}}{1-T^{p-1}}.
\label{eq:sl:b-30:1}
\end{equation}
Thus $E(T)$ has no term of degree $0,1,$ or $2$ for $p\ge5$.  Since $\deg G_d\le p-2$,
\begin{equation}
 \sum_{s\in\mathbf F_p}G_d(T+s)=0.
\label{eq:sl:b-31:1}
\end{equation}
Moreover,
\begin{equation}
 \sum_{s\in\mathbf F_p}P_d(T+s)=\varepsilon,
\label{eq:sl:b-32:1}
\end{equation}
where $\varepsilon=(-1)^d$.  Combining \eqref{eq:sl:b-27:1} and \eqref{eq:sl:b-32:1},
\begin{equation}
 \sum_{s\in\mathbf F_p}\mathcal H_{d,s}(T)
 =\frac{\varepsilon}{1-T^{p-1}}
 \equiv\varepsilon\pmod{T^{p-1}}.
\label{eq:sl:b-33:1}
\end{equation}
Hence
\begin{equation}
 \sum_s\mathcal H_{d,s}''(0),\qquad
 \sum_s\mathcal H_{d,s}'''(0)
 \in p\Zp.
\label{eq:sl:b-34:1}
\end{equation}
The coefficient of $T^2$ in the bracket of \eqref{eq:sl:b-29:1} vanishes after summing over $s$: the $E$ term is absent in low degree, the $G_d$ term vanishes by \eqref{eq:sl:b-31:1}, and the coefficient of $T^2$ in $T\mathcal H''/2$ is $\mathcal H'''(0)/2$, whose complete sum is divisible by $p$ by \eqref{eq:sl:b-34:1}.

The coefficient of $T^2$ on the left of the complete block sum is
\[
 \frac{\Delta^2U_0}{2p^2}.
\]
Equating coefficients in \eqref{eq:sl:b-29:1}, using \eqref{eq:sl:b-34:1}, and dividing by the now-known factor $p$ gives
\begin{equation}
 \boxed{
 \frac{\Delta^2U_0}{p^3}
 \equiv
 \frac1p\sum_{s=0}^{p-1}\mathcal H_{d,s}''(0)
 \pmod p.}
\label{eq:sl:b-35:1}
\end{equation}
Combining \eqref{eq:sl:b-35:1} with the exact congruence
\[
 \Delta^2U_0\equiv4p^3c_{p,x}\pmod{p^4}
\]
proved in the main text yields
\begin{equation}
 \boxed{
 4c_{p,x}\equiv
 \frac1p\sum_{s=0}^{p-1}\mathcal H_{d,s}''(0)
 \pmod p.}
\label{eq:sl:b-36:1}
\end{equation}
The parameter lift $\alpha$ has disappeared in the complete block sum.

\subsection{Adjacent-node telescope}

For $d\ge1$, direct cancellation of common factors gives
\begin{equation}
 \frac{\mathcal H_{d,s}(T)}{\mathcal H_{d-1,s}(T)}
 =-\frac{T+d+s}{T-d+s}.
\label{eq:sl:b-37:1}
\end{equation}
Define
\begin{equation}
 K_{d,s}(T)=
 \frac{2(T+s)^2}{d(T+s-d)}\mathcal H_{d-1,s}(T).
\label{eq:sl:b-38:1}
\end{equation}
A common-denominator calculation, with all apparent poles cancelled by zeros of $\mathcal H_{d-1,s}$, gives the exact rational identity
\begin{equation}
 \boxed{
 \mathcal H_{d,s}(T)+\mathcal H_{d-1,s}(T)
 =K_{d,s+1}(T)-K_{d,s}(T).}
\label{eq:sl:b-39:1}
\end{equation}
Summing \eqref{eq:sl:b-39:1} over $s=0,\dots,p-1$ leaves only the endpoints.  Direct differentiation gives
\begin{equation}
 K_{d,0}''(0)=-\frac4{d^2}.
\label{eq:sl:b-40:1}
\end{equation}
At the opposite endpoint,
\begin{equation}
 K_{d,p}(T)=(-1)^{d-1}\frac{2T}{d}
 \prod_{j=0}^{d-1}\frac{T+p+j}{T+p-d+j}.
\label{eq:sl:b-41:1}
\end{equation}
Put
\[
 P(T)=\prod_{j=0}^{d-1}\frac{T+p+j}{T+p-d+j}.
\]
Then
\begin{equation}
 K_{d,p}''(0)=(-1)^{d-1}\frac4dP'(0),
\label{eq:sl:b-42:1}
\end{equation}
and logarithmic differentiation gives
\begin{equation}
 P'(0)=P(0)\left[
 \sum_{j=0}^{d-1}\frac1{p+j}
 -\sum_{r=1}^{d}\frac1{p-r}
 \right].
\label{eq:sl:b-43:1}
\end{equation}
The exact endpoint product has the expansion
\begin{equation}
 P(0)=
 p\frac{\prod_{j=1}^{d-1}(p+j)}{\prod_{r=1}^{d}(p-r)}
 \equiv
 (-1)^d\frac pd
 \left[1+p(H_{d-1}+H_d)\right]
 \pmod{p^3}.
\label{eq:sl:b-44:1}
\end{equation}
The bracket in \eqref{eq:sl:b-43:1} satisfies
\begin{equation}
 \begin{aligned}
 &\frac1p+
 \sum_{j=1}^{d-1}\left(\frac1j-\frac p{j^2}\right)
 -\sum_{r=1}^{d}\left(-\frac1r-\frac p{r^2}\right)\\
 &\qquad\equiv
 \frac1p+(H_{d-1}+H_d)+\frac p{d^2}
 \pmod{p^2}.
 \end{aligned}
\label{eq:sl:b-45:1}
\end{equation}
Multiplying \eqref{eq:sl:b-44:1} and \eqref{eq:sl:b-45:1}, and using $H_{d-1}+H_d=2H_d-1/d$, gives
\begin{equation}
 P'(0)\equiv
 \frac{(-1)^d}{d}
 \left[1+p\left(4H_d-\frac2d\right)\right]
 \pmod{p^2}.
\label{eq:sl:b-46:1}
\end{equation}
Therefore
\begin{equation}
 K_{d,p}''(0)
 \equiv
 -\frac4{d^2}
 \left[1+p\left(4H_d-\frac2d\right)\right]
 \pmod{p^2}.
\label{eq:sl:b-47:1}
\end{equation}
The right side of \eqref{eq:sl:b-36:1} depends only on the canonical node $d$; the
lift $\alpha$ and the orientation have disappeared.  We therefore
define $c_{p,d}\in\mathbf F_p$ to be the common residue class
$c_{p,x}\bmod p$ for all admissible parameters with canonical node
$d$.  Every node occurs: for $0\le d\le(p-1)/2$ the fraction
$(d+1)/(p+1)$, in lowest terms, is an admissible parameter with canonical
node $d$.

Apply \eqref{eq:sl:b-36:1} at nodes $d$ and $d-1$, and use the telescope \eqref{eq:sl:b-39:1}.
Equations \eqref{eq:sl:b-40:1} and \eqref{eq:sl:b-47:1} yield
\begin{equation}
 \boxed{
 c_{p,d}+c_{p,d-1}
 \equiv-\frac{4H_d-2/d}{d^2}
 \pmod p.}
\label{eq:sl:b-48:1}
\end{equation}
Solving this alternating recurrence gives
\begin{equation}
 c_{p,x}
 \equiv
 \varepsilon\left[
 c_{p,0}+
 \sum_{k=1}^{d}
 \frac{(-1)^{k+1}}{k^2}
 \left(4H_k-\frac2k\right)
 \right]
 \pmod p.
\label{eq:sl:b-49:1}
\end{equation}

\subsection{Boundary node and Bernoulli form}

At $d=0$,
\begin{equation}
 \mathcal H_{0,0}(T)=1,
 \qquad
 \mathcal H_{0,s}(T)=\frac{T}{T+s}
 \quad(1\le s<p).
\label{eq:sl:b-50:1}
\end{equation}
Thus $\mathcal H_{0,s}''(0)=-2/s^2$, and \eqref{eq:sl:b-36:1} gives
\begin{equation}
 4c_{p,0}\equiv-\frac2pH_{p-1}^{(2)}\pmod p,
 \qquad
 c_{p,0}\equiv-\frac{H_{p-1}^{(2)}}{2p}\pmod p.
\label{eq:sl:b-51:1}
\end{equation}
Pairing $k$ with $p-k$ yields
\begin{equation}
 2H_{p-1}+pH_{p-1}^{(2)}\equiv0\pmod{p^3},
\label{eq:sl:b-52:1}
\end{equation}
because $H_{p-1}^{(3)}\equiv0\pmod p$.  Hence
\begin{equation}
 c_{p,0}\equiv\frac{H_{p-1}}{p^2}\pmod p.
\label{eq:sl:b-53:1}
\end{equation}
For $p\ge7$, the unit congruence
\begin{equation}
 k^{-2}\equiv k^{p-3}(2-k^{p-1})\pmod{p^2}
\label{eq:sl:b-54:1}
\end{equation}
and Faulhaber's formula give
\begin{equation}
 H_{p-1}^{(2)}
 \equiv p\left(2B_{p-3}-B_{2p-4}\right)
 \pmod{p^2}.
\label{eq:sl:b-55:1}
\end{equation}
Kummer's normalized Bernoulli congruence \cite{Was97} gives
\begin{equation}
 B_{2p-4}\equiv\frac43B_{p-3}\pmod p.
\label{eq:sl:b-56:1}
\end{equation}
Combining \eqref{eq:sl:b-51:1}, \eqref{eq:sl:b-55:1}, and \eqref{eq:sl:b-56:1},
\begin{equation}
 \boxed{
 c_{p,0}\equiv\frac{H_{p-1}}{p^2}
 \equiv-\frac13B_{p-3}\pmod p.}
\label{eq:sl:b-57:1}
\end{equation}
For $p=5$, the exact value $H_4/25=1/12\equiv3\pmod5$ agrees with $-B_2/3=-1/18\equiv3\pmod5$.
The congruence $H_{p-1}\equiv-\frac{p^2}3B_{p-3}\pmod{p^3}$ for $p\ge5$ is
classical; see \cite[Theorem~5.1(a)]{ZHSun00}.

Substitution of \eqref{eq:sl:b-57:1} into \eqref{eq:sl:b-49:1} proves the explicit formula
\begin{equation}
 \boxed{
 c_{p,x}\equiv
 \varepsilon_{p,x}
 \left[
 -\frac13B_{p-3}
 +\sum_{k=1}^{d}
 \frac{(-1)^{k+1}}{k^2}
 \left(4H_k-\frac2k\right)
 \right]\pmod p.}
\label{eq:sl:b-58:1}
\end{equation}
This completes the second associated-graded proof without any appeal to numerical verification.

\section*{Methodology and provenance}
The work was done by the author together with ChatGPT (OpenAI) between
22~July and 1~August 2026. The author chose the problem, found the paper of
Guo and Ni \cite{GN23} and proposed to build on its integrality theorem, and
directed the work over many rounds of ChatGPT sessions, including several
changes of direction. Following this direction, the ChatGPT sessions worked
out the proofs, carried out the computations and wrote all of the text; the
text was then revised several times in response to comments written by
further ChatGPT sessions. The model versions used in these sessions were
not recorded.
On 18~November 2026 Claude Opus~5.5 (Anthropic) read the proof step by step,
checked it with its own programs and found no gap. A later rewrite of the
same arguments, which is not the text published here, was read on
19~November 2026 by two GPT-6 Astra Pro (OpenAI) sessions, one for the main
theorem and one for the slope and the second-layer appendix; both judged
every result they checked to be correct.

The account of earlier work draws on a literature check by a GPT-6 Astra
Pro (OpenAI) session on 19~November 2026 and on checks of the sources made
with Claude Opus~5.5 (Anthropic). The present version is
the text of 1~August 2026 with editorial changes made with Claude Opus~5.5
(Anthropic) on 2~January 2027: the title page,
the abstract, the account of earlier work with its citations and the
bibliography, this section, the removal of notes from earlier drafts and of
two appendices that repeated Sections~\ref{quantifier-remark-and-exact-counterexample}
and~\ref{logical-dependency-and-non-circularity}, and one sentence, in
Section~\ref{sec:second-layer-summary} and in
Appendix~\ref{app:second-layer}, stating that every node occurs. No
statement or proof has been changed.

The author has read the whole paper and has checked all of its formulas by
hand. Comments and corrections are welcome.

The ancillary files contain exact-arithmetic programs for the main formulas,
described in \path{contents.csv}, and the work log \path{work_log.csv}, which
lists the sessions with their dates and the SHA-256 digests of their original output
files. The dates are those of our own records.

\end{document}